\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\else
\usepackage{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006C70}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdfauthor={Przemysław Lepiarz},pdftitle={The sharp limiting Ptolemaic gap for cubic line graphs}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\kp}{\kappa_{\rm P}}
\newcommand{\LX}{\Lambda(X)}
\newcommand{\T}{\mathcal T}

\newcommand{\per}{\operatorname{per}}
\newcommand{\dd}{\delta}
\newcommand{\gap}{\Delta}
\newcommand{\fc}{\nu_{\!f}}
\begin{document}
\pdfbookmark[0]{Part I. The limiting gap}{firstpart}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}The sharp limiting Ptolemaic gap\\[3pt]for cubic line graphs\par}
\vspace{7pt}
{\large Przemysław Lepiarz\par}
\vspace{4pt}
{\small\color{teal}Part I. The limiting gap \enspace$\cdot$\enspace Preprint 3.0 \enspace$\cdot$\enspace 18 December 2026}
\end{center}
\begin{abstract}
For line graphs of simple cubic graphs with no proper three-edge-colouring,
we prove that the minimum Ptolemaic deficit at order $t$ tends to $3/2$,
with error of order $1/t$. The same limit holds uniformly over graphs of
resistance two. Part II identifies the first correction $-4/t$
and proves stability at this scale. Resistance at least three forces a deficit of at least
$13/8-O(1/t)$. The general lower bound $F_{3/2}(t)$ is nonpositive
at small orders, including $t=10$ for the Petersen graph.
The proof uses Grenfell's reference coordinates and a
computer-assisted inequality on at most nine stars. A separate fractional
vertex cover argument places the deficit between $3r/10$ and $3r/4$
for resistance $r$. We also obtain a bound linear in the number of failed
triangles for arbitrary triangle partitions and an explicit hardness gap.
The tensor consequences are conditional. Sections, equations and
theorems are numbered separately in each part.
\end{abstract}

\section{The limit and the next threshold}
For a finite simple graph $G$ with an edge partition $\T$ into $t$ triangles,
call a pseudometric $d$ on its vertices admissible if
\begin{equation}\label{adm}
 d_{ij}d_{k\ell}\le d_{ik}d_{j\ell}+d_{i\ell}d_{jk},\qquad
 4\sum_{i<j}w_iw_jd_{ij}\le\Big(\sum_i w_i\Big)^2
\end{equation}
for all quadruples and all nonnegative weights. Define
\[
 \dd_T=\tfrac94-\per_d(T),\quad B(d)=\sum_{T\in\T}\dd_T,\quad
 \gap(G)=\min_d B(d)=\tfrac94 t-\kp(G),
\]
where $\kp$ maximizes the sum of edge lengths. Two and three equal
masses give $d_{ij}\le1$ and $\dd_T\ge0$. The admissible domain is compact.
A \emph{perfect triple} consists of any three points of perimeter $9/4$.

Write $\LX$ for the line graph of a simple cubic graph $X$ on $t$ vertices.
The three edges at each vertex form a star, hence a triangle of $\LX$.
These $t$ triangles partition its edges. A colouring uses three colours
and may have repetitions. A vertex of $X$ is bad if its star is not rainbow.
Write $r=r(X)$ for the minimum number of bad vertices. This is the
vertex resistance, equivalently the fewest edges one must remove to
obtain a three-edge-colourable graph \cite[p.~45]{tomar}.
Indeed, deleting the bad vertices leaves a properly coloured graph.
Conversely a proper colouring after vertex deletion extends by using the
missing colours at each remaining vertex. The equivalence with edge
deletion uses \cite[Theorem~7(iii)]{fiol}. Parity excludes $r=1$.

\begin{thm}[Computer-assisted]\label{sharp}
For a non-three-edge-colourable simple cubic graph $X$, put
\[
 F_a(t)=a-\frac{(27-4a/3)^2}{(t-9)(1-2\sqrt{a/t})^2}\qquad(t>9).
\]
Then
\[
\begin{array}{ll}
 r=2\quad\Longrightarrow&\displaystyle F_{3/2}(t)\le\gap(\LX)\le\frac32-\frac4{t+2},\\[4pt]
 r\ge3\quad\Longrightarrow&\displaystyle \gap(\LX)\ge F_{13/8}(t).
\end{array}
\]
Every such graph satisfies the lower bound $F_{3/2}(t)$ for $t>9$.
In the presence of a perfect triple the corresponding lower bounds on $B(d)$
are $3/2$ and $13/8$, without error. The first is sharp for every $X$
with $r=2$.
\end{thm}

\noindent
The first even order with $F_{3/2}(t)>0$ is $532$.
Indeed, $3(t-9)(1-\sqrt{6/t})^2$ increases for $t>9$ and crosses
$1250$ between $530$ and $532$.
For $t\ge5400$ and $r>0$ the condition $\gap(\LX)<3/2$
is equivalent to $r=2$. Indeed $2\sqrt{(13/8)/t}<1/28$ and
$8(149/6)^2<5391(27/28)^2$. This cutoff is only sufficient.

Let $b_t$ be the minimum of $\gap(\LX)$ over connected simple cubic
graphs of order $t$ with $r>0$. There are examples of resistance two at
every even $t\ge10$. Start with two copies of $K_4$, subdivide one edge
of each, then join the subdivision vertices by a bridge. A proper
three-edge-colouring is impossible, since each colour would have to
cross the odd cut. A proper colouring of each original $K_4$ gives a
colouring with only the subdivision vertices bad by keeping the old
colour on both halves. Replace a good vertex by a triangle with the same
three external incidences to increase the order by two. The three
distinct external colours extend by putting each colour on the opposite
edge. Keep the bridge intact. Thus
\begin{equation}\label{limit}
 \boxed{\quad \lim_{t\to\infty,\ t\ {\rm even}} b_t=\frac32,
 \qquad \frac32-b_t=\Theta(1/t).\quad}
\end{equation}
The limit is unchanged if disconnected graphs are allowed or if we
require connected bridgeless graphs. For the latter, start from Petersen
\cite{cubic}. Give the five spokes one colour and alternate the other
two along each of the two five-cycles, leaving one bad vertex per cycle.
Triangle expansion preserves bridgelessness and cannot create a proper
colouring, since in any such colouring the three edges leaving a triangle
have distinct colours by parity and the triangle contracts.

\paragraph{Context.}
Tomar \cite[Section 8.6]{tomar} established a quantitative relation
between this relaxation and colouring. The earlier uniform and cubic
bounds were $3/10$ and $11/20$ \cite{uniform,cubic}. Grenfell
\cite[Theorem~9]{grenfell} proved that the minimum for general
non-three-colourable partitions is $3/4-1/t+o(1/t)$. For class-two
cubic line graphs his Theorem~5 gives a lower bound tending to one.
His Theorem~7 gives a strict finite bound of
$\min\{(t+14)/40,7/10\}$, hence at least $3/5$.
The new argument uses his coordinates. It charges every possible local
failure either to a recolouring or to a polynomial inequality.
Section~\ref{fractional} instead works with the earlier matching method.
Part II strengthens~\eqref{limit} to $b_t=3/2-4/t+o(1/t)$.
The companion preprint \cite[Theorem~1]{uniformv3} proves that the sharp
uniform lower bound for non-three-colourable graphs with a triangle
partition is $11/20$, with strict inequality for $t\ge7$.

Assume $r>0$. For the star triangle partition of $\LX$, let $\nu$ be the maximum
total weight of inclusion-minimal subfamilies whose unions are not
three-colourable. The weights are nonnegative and sum to at most one
through each triangle. The packing bound \cite[Theorem~1]{packingv3}
gives
\[
 \gap(\LX)\ge\frac{11\nu}{20},
 \qquad \gap(\LX)>\frac{11\nu}{20}\quad\text{if }t>6\nu.
\]
Every such subfamily contains a non-rainbow star in any colouring,
so $\nu\le r$. The fractional vertex cover in
Section~\ref{fractional} uses the conflict graph of local colourings.

\section{A local inequality on nine stars}\label{coords}
We use the coordinates of Grenfell \cite[Lemma~2]{grenfell}.
Part II, Appendix~\ref{coordproof}, gives a complete derivation from the admissibility
conditions, independent of the results in Part I.
If a reference triple has deficit $\rho^2<1/4$, there are vectors
$u(e)\in[0,1]^3$, one for each point $e$, of coordinate sum two, and a scale
$K$ satisfying
\begin{equation}\label{coords1}
 \frac34\le K\le\frac34+\frac{2\rho}{1-2\rho},
 \quad
 \frac{d_{ef}}K\le u_i(e)u_j(f)+u_j(e)u_i(f)\qquad(i\ne j).
\end{equation}
Here the points are edges of $X$. Choose a least coordinate of each
$u(e)$ as its colour, resolving ties once. Set
\[
 x_e=\tfrac32\min_i u_i(e)\in[0,1],\qquad
 Y_v=9-\frac3K\sum_{\{e,f\}\subseteq E(v)} d_{ef},
\]
where $E(v)$ is the incident triple. Thus $Y_v$ is three times the
normalized deficit in \cite{grenfell}. In particular
\begin{equation}\label{transfer}
 \dd_v=\frac K3 Y_v-3(K-3/4).
\end{equation}

\begin{lem}[Local tests]\label{tests}
Write $x,y,z$ for the three scaled heights in any order at a vertex and
$Y$ for its value. Then
\begin{align}
 Y&\ge 2x-xy,\label{g}\\
 Y&\ge 3-2x-2y+2xy &&\text{if the first two colours agree},\label{f}\\
 2Y&\ge 3-x &&\text{if the vertex is bad}.\label{new}
\end{align}
In particular $Y\ge x$, and $Y\ge1$ at every bad vertex. A monochromatic
star satisfies $Y\ge9-4(x+y+z)$. A rainbow star satisfies
\begin{equation}\label{rain}
 3Y\ge 6(x+y+z)-8(xy+xz+yz).
\end{equation}
\end{lem}
\begin{proof}
The first two inequalities are Grenfell's Lemma~3 in this scaling.
We give an integer check of both along with~\eqref{new}. Sort each
vector increasingly with its chosen colour first. In a fixed order
the region has vertices
$(0,1,1),(1/2,1/2,1),(2/3,2/3,2/3)$, since the complementary vector is
a decreasing probability vector. For each of the three distances take
a convex combination of the three bounds in~\eqref{coords1}. The
slack after substitution is affine in each vector separately. It
therefore suffices to check the $27$ triples of corners.
Fix the first order to be $012$ by a common coordinate permutation.
There are $36$ pairs of remaining orders for~\eqref{g}. For the other
tests place a repeated pair first. There are $12$ choices of orders and
three tests, namely~\eqref{f} and~\eqref{new} on a member of the pair
and on the third edge. Swapping the pair covers the other member.
The supplement supplies all $72$ choices of coefficients.

For a monochromatic star, use the common index and any other index on
each pair. This bounds each distance divided by $K$ by the sum of its
two unscaled heights. For a rainbow star name the incident edges by
their colours, let $p_{ij}=1-u_j(e_i)$, and put $h_i=u_i(e_i)=2x_i/3$.
For $i\ne j$ use indices $i,j$ to bound the normalized distance by
$1-p_{ij}-p_{ji}+p_{ij}p_{ji}+h_i h_j$.
Now $\sum_{j\ne i}p_{ij}=h_i$. Bounding $p_{ij}p_{ji}$ by $h_i h_j$
and summing proves~\eqref{rain}.
\end{proof}

\begin{prop}[Nine stars]\label{nine}
Assume~\eqref{coords1}. If $r>0$, there is a set of at most nine vertices
of $X$ with $\sum Y_v\ge6$. If $r\ge3$, some such set has
$\sum Y_v\ge13/2$.
\end{prop}
\begin{proof}
Write $k$ for the number of bad vertices in the chosen coordinate
colouring. Each colour has even total incidence and $t$ is even. At
the bad vertices each colour therefore occurs $k\bmod 2$ times modulo
two. If $k=1$ all three colours occur there, a contradiction.

If $k\ge7$, take seven bad vertices. For $k=6$ these vertices suffice
for the first bound. There is an edge to a good vertex, since otherwise
all bad vertices lie in components of order at most six, which can be
properly coloured. Indeed the only connected simple cubic graphs of
these orders are $K_4$, the triangular prism and $K_{3,3}$, as is seen
by taking complements. For a boundary edge of height $x$, the bad
endpoint contributes at least $3/2-x/2$ and the good endpoint at least
$x$. This gives the extra half unit.

For $k=5$ at least three edges leave the bad set, one of each colour
by parity. At least two distinct bad vertices meet these edges, since
a single one would have to be rainbow. Select one boundary edge at
each of two such vertices. Its bad endpoint gains at least
$(1-x)/2$ above one. A good endpoint pays $x/2$ per selected edge,
even for two requests, by $Y\ge x$. This gives six.
For the stronger assertion, at least three bad vertices have boundary
edges. Otherwise choose three with all neighbours in the bad set,
properly colour the edges induced by these three, and fill the remaining
incidences at each of them independently. This leaves at most two bad
vertices. We can select three distinct bad vertices and one boundary
edge at each so that no good endpoint receives all three. Failure would
force every boundary edge to end at a single good vertex. The resulting
six vertices form a union of cubic components of order at most six.
Thus three half-unit gains give $13/2$.

\paragraph{The finite part.}
It remains to consider $k=2,3,4$ for the first assertion and $k=3,4$
for the second. Start with all $k$ bad vertices. Record their induced
edges, together with the colour and inside endpoint of each outgoing
edge, called a stub. A patch has $n$ recorded vertices. All unrecorded
vertices are good. The proof is a finite tree using three operations.

\emph{Recolour.} Keep every stub colour and change the internal colours.
If this gives no bad vertex, the original assumption $r>0$ fails.
For the second assertion, at most two bad vertices suffice for a
contradiction. The checker tries the three colours on every internal
edge, abandoning a branch as soon as the allowed count is exceeded.

\emph{Grow.} Expose the far endpoint of one specified stub. This adds
a good vertex. The other incident edges that return to the patch must
use different old endpoints and different colours, also distinct from
the specified endpoint and colour. Enumerate every such choice of zero,
one or two returning edges. Supply the missing colours on new stubs.
Equal-coloured stubs at one old vertex are interchangeable, since no
condition on their heights is inherited from an earlier node.

\emph{Certify.} Let $W$ be the sum of the $9-n$ largest exterior $Y$
values, using all of them if fewer remain. In any group of stubs with
a common inside endpoint, the far endpoints are distinct by simplicity.
They are also distinct in any group with a common colour because
exterior vertices are good. Hence for each such group $J$,
\begin{equation}\label{outside}
 W\ge\sum_{e\in I}x_e\quad
 \bigl(I\subseteq J,\ |I|=\min(|J|,9-n)\bigr).
\end{equation}
Set $S=W+\sum_{v\ {\rm recorded}}Y_v$. Under failure of the assertion
the affine form $P=6-S$ or $P=13-2S$, respectively, is strictly
positive. Each certificate gives the identity
\begin{equation}\label{cert}
 N P+\sum_{i,j}a_{ij}L_iL_j+\sum_\ell b_\ell Q_\ell=0,
 \qquad N>0,\quad a_{ij},b_\ell\ge0
\end{equation}
with integer coefficients. The $L_i$ are $1$, $P$, nonnegativity and
unit interval slacks for the appropriate variables, the slacks
in~\eqref{outside}, and affine local tests from Lemma~\ref{tests},
including $Y\ge2x-y$ and $Y\ge3-2x-2y$. The $Q_\ell$ are the slacks
in~\eqref{g}, \eqref{f} and \eqref{rain}. The sign of $P$ makes
\eqref{cert} impossible. All variables are formal, with one $x$ for
each edge or stub and a single $Y$ per recorded vertex.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
Target & $k$ & Initial patches & Growth nodes & Recolour & Linear & Quadratic\\
\midrule
$6$ &2&9&215&649&55&339\\
&3&36&236&514&542&111\\
&4&715&59&224&663&0\\
\midrule
$13/2$ &3&36&24&147&32&6\\
&4&715&31&565&259&10\\
\bottomrule
\end{tabular}
\end{center}

To check coverage, enumerate the non-rainbow colour multisets at the
$k$ vertices, sorted and reduced under global colour permutations.
Retain precisely the parity condition above. Pair any equal-coloured
slots at distinct vertices, at most once per vertex pair. Unpaired slots
are stubs. Permutations among vertices of the same type give equivalent
initial patches. The checker generates this set independently of the
certificate and checks each growth node against all of its possible
children. The table gives the complete counts. Every leaf either
recolours or proves~\eqref{cert}. The computation is described in
Section~\ref{check}. This finishes the proposition.
\end{proof}

\paragraph{Transferring the local bound.}
Let $a=3/2$ for the first assertion or $13/8$ for the second.
Proposition~\ref{nine} gives $\sum Y_v\ge4a$ on at most nine stars.
A perfect reference has $K=3/4$, giving $B(d)\ge a$ by~\eqref{transfer}.
Otherwise we need only consider $B(d)<a$ and $t>9$. Take the star
of least deficit $\rho^2\le B(d)/t<a/t<1/4$ as reference. Put
$e=K-3/4$. Retaining the minimum on unused stars gives
\begin{align*}
 B(d)&\ge a-(27-4a/3)e+(t-9)\rho^2\\
 &\ge a-\frac{2(27-4a/3)}{1-2\sqrt{a/t}}\rho+(t-9)\rho^2
 \ \ge\ F_a(t).
\end{align*}
The last step minimizes the quadratic. This proves the lower half of
Theorem~\ref{sharp}.

\section{Resistance and the matching inequalities}\label{fractional}
For an arbitrary triangle partition let $\beta$ be the minimum number of
non-rainbow triangles over all vertex three-colourings, as in
\cite[Proposition~8.27]{tomar}. In the cubic setting $\beta=r$. The next
proof is independent of the nine-star computation.

\begin{thm}\label{res}
Define
\[
 H(t,m)=\min\left\{\frac{3t}{50},\frac{t+7m}{40},\frac{7m}{20}\right\}.
\]
For every triangle partition, $\gap(G)\ge H(t,9\beta/14)\ge
27\beta/350$. If each triangle has a vertex in no other partition triangle (a private vertex), one may replace
$9\beta/14$ by $\beta$. For every nonempty simple cubic graph,
\begin{equation}\label{resineq}
 \frac{3r}{10}\le
 \min\left\{\frac{t+7r}{40},\frac{7r}{20}\right\}
 \le\gap(\LX)
 \le\frac{3r}{4}-\frac{r^2}{4(t+r/3)}.
\end{equation}
\end{thm}

\begin{proof}[Proof of the lower bounds]
For the empty partition $\gap=\beta=H(0,0)=0$. Otherwise take a
reference triangle of minimum deficit $s$. For each partition
triangle choose a bijection to the reference minimizing the sum of its
three matching distances. The matched indices are its local colours.
The conflict graph $J$ has the triangles as vertices. Two are adjacent
if their local colours disagree at a shared vertex. Label the reference
$012$ and the matched triangle $345$ in the minimizing order.
For $(a,b,q)=(5/2,1/4,7/40)$ and $(3/2,23/100,3/20)$ we use
\[
 \dd_{345}+as+b(d_{13}-d_{03})+(d_{02}-d_{12})/16>q.
\]
These are the two rows of \cite[Section~6, equation~(9)]{grenfell}.
The supplement supplies integer certificates for both, generated without
using Grenfell's certificate files.
For an edge $TU$ of $J$, order the reference first by the disputed
indices $i,j$ for $T$ and then by $j,i$ for $U$, permuting the matched
positions accordingly. Both corrections cancel as in
\cite[Section~2]{uniform}. The same minimizing matchings work for both
rows. Thus $\dd_T+\dd_U>\max\{7/20-5s,3/10-3s\}$.
Subtracting the two baseline deficits gives
\begin{equation}\label{edge}
 (\dd_T-s)+(\dd_U-s)>
 \max\{3/10-5s,\ 7/20-7s\}.
\end{equation}

Let $\fc$ be the minimum total weight of a fractional vertex cover of
$J$. Each weight is in $[0,1]$ and the two weights on each edge sum to
at least one. Dividing the nonnegative excesses $\dd_T-s$ by the
right hand side of~\eqref{edge} when positive, then truncating at one,
shows that for $0\le m\le\fc$,
\[
 B(d)\ge ts+m\max\{0,3/10-5s,7/20-7s\}.
\]
Minimizing over $s\ge0$ gives $H(t,m)$. More explicitly the answer
is $3t/50$ for $t\le5m$, $(t+7m)/40$ for $5m\le t\le7m$ and
$7m/20$ for $t\ge7m$. It is nondecreasing in $m$.

We justify the values of $m$ used above. There is a minimum cover
taking only the values $0,1/2,1$. Indeed, for a uniformly chosen
$\theta\in(0,1/2)$ round weights below $\theta$ to zero and those above
$1-\theta$ to one, rounding all others to $1/2$. This preserves feasibility
and each expected weight. Choose such an optimum with the fewest halves.
Every half has at least two half neighbours. An isolated half in the
induced graph could be set to zero, and a leaf and its only half
neighbour could be changed to zero and one.

Let $p$ count the ones and $h$ the halves. Keep the local colours of
the zero triangles. They agree wherever necessary. At any half triangle,
previously fixed vertices agree with its local assignments. Colouring
all free vertices independently and uniformly makes each half rainbow
with probability at least $2/9$. Consequently
\[
 \beta\le p+7h/9\le (14/9)\fc.
\]
If every triangle has a private vertex, leave one such vertex per triangle
until last. The other two colours at a half triangle differ with
probability at least $2/3$, giving $\beta\le p+h/3\le\fc$.
The general estimate uses also $\beta\le7t/9$ by random colouring.

For cubic line graphs $J$ is a subgraph of $X$. Every half vertex has
at least two half neighbours in $X$, hence at most one edge already
fixed by a zero vertex. A maximum cut of the graph induced in $X$ by
the halves leaves at most one same-side neighbour per vertex, since
moving a vertex cannot increase the cut and degrees are at most three.
Choose a side of maximum cardinality. Its induced edges form a matching. Each such
edge can be given a colour avoiding the at most two previously fixed
colours at its ends. Fill the other free slots at the chosen vertices
independently. This makes at least $h/2$ of these vertices good, so $r\le
p+h/2=\fc$. The $13/15$ theorem of Albertson and Haas for simple
cubic graphs \cite{ah,bel} gives $r\le(2/15)|E(X)|=t/5$ componentwise.
Hence $H(t,r)$ gives the stated bound. In particular it gives
$7r/20$ when $t\ge7r$. In the range $5r\le t<7r$ the smaller
term is $(t+7r)/40$.
\end{proof}

\begin{proof}[Upper bounds in Theorems~\ref{sharp} and~\ref{res}]
Take a maximum properly three-edge-coloured subgraph, leaving $r$
edges blank. The blank edges form a matching. Indeed if $uv,uw$ are
blank, $u$ must have one coloured edge, say of colour $a$, since an
entirely blank star allows an insertion. By maximality $v,w$ each
see both other colours $b,c$ and miss $a$. The $a,b$ path from $u$
can reach at most one of $v,w$, both of which have degree one in these
colours. Interchange $a,b$ on the component of the other endpoint.
One can now insert a $b$ edge at $u$, a contradiction.

Each blank edge has distinct missing colours at its ends, say $i,j$.
Giving it either $i$ or $j$ leaves exactly one bad star with a
repeated colour and with singleton the remaining colour $k$.
The singleton does not depend on this choice. Let $B$ be the least
frequent singleton and let $A,C$ denote the other colours. For
$\ell\ge2r/3$ bad stars the singleton belongs to $\{A,C\}$.
Choose the repeated colour so these $\ell$ stars use exactly $A,C$.
The other $r-\ell$ stars use $B$ and one other colour.

Use the three sites of \cite{uniform,grenfell} with
\[
 d_{AC}=1-v^2,\qquad d_{AB}=d_{BC}=(1+v)/2,\qquad v=1/2-h,\quad 0\le h\le1/2.
\]
The triangle inequalities hold and any quadruple repeats a site, giving
Ptolemy. In order $A,B,C$, the matrix $(1-2d_{ij})$ is
$qq^\top+(1-v^2)pp^\top$ for $q=(-v,1,-v)^\top$ and $p=(1,0,-1)^\top$,
so the mass test holds. Pull the distances back along the colouring.
The $t-r$ good stars each lose $h^2$. A bad star on $A,C$ loses
$3/4-2h+2h^2$ and any other bad star loses $3/4+h$. Thus
\begin{equation}\label{witness}
 B(d)=\tfrac34r-(3\ell-r)h+(t-r+2\ell)h^2.
\end{equation}
At $h=(3\ell-r)/(2(t-r+2\ell))\in[0,1/2]$ the improvement over
$3r/4$ is $(3\ell-r)^2/(4(t-r+2\ell))$. This increases with $\ell$
on the indicated interval, giving~\eqref{resineq} at $\ell=2r/3$.
For $r=2$, parity forces the two singleton colours to agree, so
$\ell=2$ and the improvement is $4/(t+2)$. At $h=0$ every good star is
perfect and the deficit is $3/2$. This also proves sharpness with a
perfect triple.
\end{proof}

The value $3/2-4/(t+2)$ also appears in Tomar
\cite[after Corollary~8.28]{tomar} for particular snarks. Here it applies
to all resistance-two graphs, including those with bridges. Since there
are arbitrarily large such graphs, the coefficient $3/4$ of $r$ in a
universal upper bound cannot be decreased.

\section{An explicit hardness gap}\label{hard}
Tomar \cite[Corollary~8.29]{tomar} used the same hardness theorem of
Austrin, O'Donnell, Tan and Wright to obtain a gap
$10^{-6}(1/153-\epsilon)t$ for $0<\epsilon<1/153$.
We improve the constant and restrict the output to partitions with a
private vertex in every triangle. The reduction below removes parallel
edges while preserving the failed fraction up to an arbitrarily small
additive error. The private-vertex bound then applies directly.
\begin{cor}\label{hardcor}
For every fixed $0<\epsilon<1/17$, it is NP-hard, given a simple graph
and a partition into $t$ triangles each with a private vertex, to distinguish
\[
 \kp(G)=9t/4
 \quad\text{from}\quad
 \kp(G)<9t/4-\tfrac7{20}(1/17-\epsilon)t .
\]
\end{cor}
\begin{proof}
Start with the perfect-completeness hardness theorem of Austrin,
O'Donnell, Tan and Wright \cite[Theorem~1.1]{aotw}. In its weighted
form the yes case has a proper three-colouring on positive-weight
edges. In the no case every three-colouring leaves monochromatic
weight more than $1/17-\epsilon/3$ out of total weight one.
For $N$ edges put $M=\lceil 3N/\epsilon\rceil$ and replace edge $e$
by $\lfloor Mw_e\rfloor$ copies. In the no case the monochromatic
fraction exceeds $1/17-2\epsilon/3$, since the numerator loses at most
$N$ copies and the denominator is at most $M$. The total is positive.

\paragraph{Removing multiplicities.}
Choose a prime $q>\max\{M,(9/\epsilon)^2\}$ of polynomial size, possible
by Bertrand's postulate and trial division. Replace each vertex by a
copy of $\mathbb F_q^2$. Orient each distinct pair once. For multiplicity
$m$ choose $m$ distinct shifts $s\in\mathbb F_q$ and connect $(x,y)$
on the first side to $(a,b)$ on the second if
\[
 y=ax+b+s
\]
for a chosen shift. This gives a simple graph. Each shift contributes
$q^3$ edges. A proper colouring lifts to a proper colouring of the copies.

For a fixed shift the $q^2$ by $q^2$ incidence matrix $D$ has all row
and column sums $q$. Two distinct rows have one common neighbour when
their $x$ coordinates differ, and none otherwise. Hence
$DD^\top=qI+J-I_q\otimes J_q$, where $J$ is the all-ones matrix of
order $q^2$. On vectors orthogonal to the constants the operator norm
of $D^\top$ is at most $\sqrt q$. For any two subsets of the clouds,
subtract the means of their indicator vectors. Each centred vector
has norm at most $q$, so the fraction of edges between the subsets
differs from the product of their densities by at most $1/\sqrt q$.
Sum this bound over the three colours and average over copies.
Choosing an independent uniform representative in each cloud gives
a colouring of the original multigraph whose expected monochromatic
fraction differs from the cloud fraction by at most $3/\sqrt q$.
Thus every colouring of the simple graph in the no case has
monochromatic fraction greater than $1/17-\epsilon$.

Finally retain each edge and complete it to a triangle with one new
private vertex. The minimum number of non-rainbow triangles is exactly
the minimum number of monochromatic old edges. A proper colouring gives
equality by using the equilateral sites at $h=0$.
In the no case apply the private-vertex bound of Theorem~\ref{res}
with $m=(1/17-\epsilon)t<t/7$. Strictness follows from monotonicity
and strict increase of $H(t,m)$ up to $t/7$.
\end{proof}

\section{Which conclusions transfer to tensors?}
Let $\tau(G)$ be the unit-wire graph tensor exponent in
\cite[Section 8]{tomar}. Under (H1), (H3), (H5), (H6) and (H13)
of that version, Propositions~8.2 and~8.4 there give
$L(G)\le\tau(G)\le\kp(G)$, where $L$ maximizes the three-block price.
Over infinite fields (H3) can be dropped as explained there.
Thus every lower bound on the deficit transfers. We verify explicitly
that the cubic upper bounds do too.

Let $x,y,z$ count pairs across $AB,BC,AC$ in the colouring used
in~\eqref{witness}. Then $z=t-r+2\ell\ge t$, $x,y\le t$ and
$t-r\le x,y,z\le t+r$. Since $r\le t/5$, the reciprocals satisfy strict
triangle inequalities. In the first case of \cite[Definition~8.1]{tomar},
\[
 L(\LX)\ \ge\ \frac{(xy+yz+zx)^2}{4xyz}
 \ \ge\ z+\frac{x+y}{2}+\frac{(x+y)^2}{16z}.
\]
The difference in the second inequality is
$(x-y)^2(4z^2-xy)/(16xyz)\ge0$. The right side is the largest score
$z(1-v^2)+(x+y)(1+v)/2$, attained at $v=(x+y)/(4z)$.
Consequently~\eqref{resineq}, the two resistance regimes of
Theorem~\ref{sharp}, and~\eqref{limit} hold for the tensor deficit under
these assumptions. In the yes case of Corollary~\ref{hardcor} the
three-block weights are $(t,t,t)$, so $L=9t/4$ and the same hardness
gap holds for $\tau$.

\paragraph{Scope.}
The constants $3/10$ and $3/4$ replace $10^{-6}$ and $9/4$ in the
resistance comparison of \cite[Corollary~8.28]{tomar}. For $r=2$
the finite lower bound in~\eqref{resineq} recovers Grenfell's finite
estimate. In particular this argument does not improve the numerical
upper bound on $\kp$ for the Petersen line graph. For $r\ge3$ it gives
a finite bound of at least $9/10$, independently of the asymptotic
argument. The constant $13/8$ is a lower bound for the next regime.
Its optimality is open here.

\section{Verification and dependencies}\label{check}
Run \texttt{python3 verify.py} in the supplement using Python 3.10 or
later. The script uses integer arithmetic and the standard library.
It needs no solver. In \texttt{local.json} the three consecutive blocks
of three weights refer to pairs of points $01,02,12$ in that order.
Each block gives the weights on coordinate pairs $01,02,12$, divided
by their sum. The two permutations following each test name specify
coordinate orders at the second and third points. The tests
\texttt{first} and \texttt{last} implement~\eqref{new}. Coordinates
are multiplied by six and the $x$ variables by four.

The second input, \texttt{patches.json.gz}, contains the initial patches
and their trees. Its two target flags distinguish $6$ and $13/2$.
The routine \texttt{polynomials} in the verifier fixes the ordering and
scaling of the slacks. Index $0$ in the linear list means the constant
one. In a row $(i,j,w)$, $i=-1$ contributes $wQ_j$ and otherwise the
contribution is $wL_iL_j$. The positive denominator is $N$ in~\eqref{cert}.
Every constant, linear and quadratic coefficient must cancel exactly.
The search used floating-point linear programming and rational recovery.
Only the resulting integer identities and the enumerations enter the
finite proof.

For the coordinate construction see Part II, Appendix A. For the two
matching inequalities of \cite[Section~6]{grenfell} the supplement
\texttt{matching/verify\_matching.py} checks eleven leaves independently
of Grenfell's certificate files. In each leaf a positive integer
combination of nonnegative quadratic tests and products of nonnegative
affine forms has a negative definite matrix. The accompanying notes
specify the branch comparisons and the tests used.
The reductions to those checks, the applications and the asymptotics
are written proofs. There is no Lean verification of this draft.

\paragraph{Provenance.}
An OpenAI model developed the arguments and verification code and
drafted the manuscript. This draft awaits human review.

\clearpage
\pdfbookmark[0]{Part II. The first-order correction}{secondpart}
\setcounter{section}{0}
\setcounter{equation}{0}
\setcounter{thm}{0}
\renewcommand{\theHsection}{ii.\arabic{section}}
\renewcommand{\theHequation}{ii.\arabic{equation}}
\renewcommand{\theHthm}{ii.\arabic{thm}}
\fancyhead[L]{\small\color{navy}The first-order correction for cubic line graphs}
\fancyhead[R]{\small\color{teal}Part II}
\setlength{\parskip}{3pt}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}The first-order correction to the $3/2$ limit\\[3pt]
for cubic line graphs\par}
\vspace{8pt}
{\large Przemysław Lepiarz\par}
\vspace{4pt}
{\small\color{teal}Part II \enspace$\cdot$\enspace Preprint 3.0
\enspace$\cdot$\enspace 18 December 2026}
\end{center}

\begin{abstract}
For simple cubic graphs of resistance two, the Ptolemaic gap is
$3/2-4/t+o(1/t)$ uniformly as the number of vertices $t$ tends to infinity.
We resolve the equality cases in the nine-star bound by verifying
1701 integer identities. In the limit, the two colour conflicts lie
on disjoint odd cycles, each of which admits Grenfell's first-order
estimate. We also determine the distribution of deficits outside
eight stars. For resistance $r=o(t)$, we prove the lower bound
$5r/12-O(r^2/t)$.
\end{abstract}

\section{Main result}
Let $X$ be a finite simple cubic graph on $t$ vertices. The points
of its line graph $\LX$ are the edges of $X$. The three edges at a
vertex $v$ form a triangle in $\LX$, which we call the star at $v$.
Each edge of $\LX$ belongs to exactly one star. A star is bad in a
three-edge-colouring if a colour occurs more than once, and good
otherwise. The resistance $r$ is the minimum number of bad stars over
all such colourings. Equivalently, $r$ is the minimum number of edges
whose deletion allows a proper three-edge-colouring (Part I, Section~1).

A pseudometric $d$ on the points of $\LX$ is admissible if it
satisfies Ptolemy's inequality and the mass inequality
\[
 d_{ij}d_{k\ell}\le d_{ik}d_{j\ell}+d_{i\ell}d_{jk},
 \qquad 4\sum_{i<j} w_i w_j d_{ij}\le\left(\sum_i w_i\right)^2
\]
for all choices of points and all nonnegative masses $w_i$.
Write $\per_d(v)$ for the perimeter of the star at $v$ and set
$\dd_v=9/4-\per_d(v)$, $B=\sum_v\dd_v$, and $\gap(\LX)=\min_d B$.
Three equal masses give $\dd_v\ge0$. Two equal masses give
$d_{ij}\le1$, so compactness ensures that the minimum exists.

\begin{thm}\label{main}
For $r=2$, uniformly over $X$ as $t\to\infty$,
\[
 \boxed{\displaystyle\gap(\LX)=\frac32-\frac4t+o(1/t).}
\]
If $B=3/2-4/t+o(1/t)$ and the deficits are arranged in decreasing
order, then
\[
 t^2\dd_{(t)}\longrightarrow4,\qquad
 \sum_{j=9}^{t}|\dd_{(j)}-4/t^2|=o(1/t).
\]
\end{thm}

Part I proves that $3/2-O(1/t)\le\gap(\LX)\le3/2-4/(t+2)$ for
$r=2$ and $\gap(\LX)\ge13/8-O(1/t)$ for $r\ge3$
(Part I, Theorem~\ref{sharp}). It follows that the minimum over all class~II
cubic graphs of order $t$ has the same expansion as in
Theorem~\ref{main} as even $t\to\infty$. The same holds for the minimum
over connected bridgeless class~II cubic graphs, since such graphs of
resistance two exist for every even $t\ge10$ (Part I, Section~1).
The theorem concerns the geometric gap. The exact gap for the
Petersen graph and the unconditional value of the tensor exponent
remain open here.

\section{Choice of colours in the limit}
Consider an arbitrary sequence with $r=2$, $t\to\infty$, and $B<3/2$.
Put $\rho^2=\min_v\dd_v$ and take a star attaining this minimum as our
reference triple. Appendix~\ref{coordproof} gives the construction
of Grenfell \cite[Lemma~2]{grenfell}. For each edge $e$ it yields a vector
$u(e)\in[0,1]^3$ whose coordinates sum to two and a scale $K$ with
\begin{equation}\label{ii-coords}
 \frac34\le K\le\frac34+\frac{2\rho}{1-2\rho},\qquad
 d_{ef}/K\le u_i(e)u_j(f)+u_j(e)u_i(f)\quad(i\ne j).
\end{equation}
Averaging the three bounds shows that $d_{ef}/K\le1$.
Let $h_e=\min_i u_i(e)$, $x_e=3h_e/2$, $D_v=3-\per_d(v)/K$,
and $Y_v=3D_v$. Then $\dd_v=KY_v/3-3(K-3/4)$. The nine-star bound
of Part I (Proposition~\ref{nine}) and its application give
\[
 3/2>B\ge 3/2-50\rho/(1-2\rho)+(t-9)\rho^2.
\]
As $\rho^2\le B/t$, we have $\rho\to0$. The displayed inequality
then gives $0<\rho=O(1/t)$ and $B\to3/2$. For any sequence of
sets of stars with uniformly bounded size, even if the stars vary
with $X$, it follows that
\begin{equation}\label{budget}
 \sum Y_v\le 6+o(1).
\end{equation}
Indeed, for such a set $F$ the sum is at most
$3(B+3|F|(K-3/4))/K$. The scale error is used only on bounded sets.

Choose colours $c_e$ with $\max_e(u_{c_e}(e)-h_e)=o(1)$.
Exact coordinate minima are one such choice. Whenever the argument
uses a bounded number of stars, label the relevant positions along
the sequence. After passage to a subsequence, their incidences and
colours are fixed and their coordinates and distances converge.
Each fixed colour then attains the coordinate minimum in the limit.
The local tests of Part I (Lemma~\ref{tests}) apply to these limit
data. For any two heights $x,y$ at the same star, with colours
$c_x,c_y$, they give
\begin{equation}\label{ii-tests}
 Y\ge 2x-xy\ge x,\quad
 Y\ge3-2x-2y+2xy\ \text{if }c_x=c_y,\quad
 2Y\ge3-x\ \text{at a bad star}.
\end{equation}

For any sequence of such colour choices there are at most six bad
stars eventually. Otherwise we could follow seven bad stars on a
subsequence, each contributing at least one in the limit by
\eqref{ii-tests}, contrary to \eqref{budget}. Resistance gives at least
two bad stars. Fix any initial subsequence. Let $S\subseteq\{2,\ldots,6\}$
consist of the counts realised eventually on a further subsequence
by a choice with $\max_e(u_{c_e}(e)-h_e)\to0$. Exact minima and
the pigeonhole principle give $S\ne\varnothing$. Fix a subsequence
and colours realising $k=\max S$. Any admissible recolouring on
a further subsequence with a larger constant count would contradict
this same maximum.
Until the end of Section~\ref{cycles}, equalities involving heights, coordinates,
distances, or deficits refer to their limits.

\begin{lem}\label{strict}
Every edge incident with a good star has limiting height $x<1$
whenever that height is followed along a convergent subsequence.
\end{lem}
\begin{proof}
If $x=1$, all three coordinates tend to $2/3$, so either other
colour is also an admissible choice. Recolouring the edge spoils its
good endpoint. If the other endpoint is bad, at most one of the
two new colours can repair it. Choose a colour that leaves it bad.
If both endpoints are good, either choice spoils both. In either
case the new colouring increases $k$ on a further subsequence.
\end{proof}

We exclude $k=6$ and $k=5$. If there are six bad stars and no edge
from a bad star to a good one, all bad stars lie in cubic components
on at most six vertices. Each such simple component is properly
three-edge-colourable. Recolouring them would give resistance zero.
Thus there is an edge to a good star. By Lemma~\ref{strict} and
\eqref{ii-tests} its bad endpoint has $Y>1$, exceeding the budget.

For five bad stars the number of boundary edges of each colour is
odd. There are an odd number of good stars, each with one incidence
of that colour, and a good-to-good edge accounts for two such
incidences. Thus at least three boundary edges leave the bad
stars. If all leave a
single bad star, its three edges are all boundary edges and each has
a different colour, which would make that star good. Hence at least
two bad stars have a good neighbour.

If at least three bad stars have good neighbours, choose three of
them and one boundary edge at each so that the good endpoints are
not all the same. Such a choice fails only if all boundary edges
end at one good star. Then this star and the five bad stars form
a union of cubic components of order at most six, which can be
properly recoloured. Each of the chosen edges supplies $(1-x)/2$
above one at its bad endpoint and a charge of $x/2$ at its good
endpoint. A good endpoint can cover up to two such charges by
$Y\ge x$ for each incident height. The total is at least $13/2$,
contrary to \eqref{budget}.

If exactly two bad stars have good neighbours, they admit boundary
edges with distinct good endpoints because the graph is simple and
there are at least three boundary edges. Charge the full $x$ at
each of these two good endpoints. Equality in the budget forces
$x=0$ on both chosen edges and $Y=3/2$ at both bad endpoints.
Each of the other three bad stars has $Y=1$, so all its heights
are one. At least one of the three is adjacent to a boundary bad
star, since a simple cubic component cannot have at most three
vertices. At that boundary star the heights 1 and 0 give $Y\ge2$
by \eqref{ii-tests}, a contradiction.

\section{Equality on nine stars}\label{finite}
\begin{lem}\label{rigid}
For the chosen colouring, exactly two bad stars remain. Each has
one colour occurring twice and one occurring once.
\end{lem}
\begin{proof}
For $k=2,3,4$ use the search trees for target~6 from
Part I, Section~\ref{coords}. Each tree starts with all bad stars and
records at most nine stars. The outer endpoints of the open edges
are good. The trees are finite, so a further subsequence follows
the same path to a leaf with fixed incidences and colours. A
recolouring leaf would yield a proper colouring of $X$ and is
therefore impossible. At a polynomial leaf write $F$ for the
recorded set of stars and set
\[
 W=6-\sum_{v\in F}Y_v.
\]
This choice of $W$ adapts the Part I certificate to the equality
case. For any additional bounded set of stars, pass to a further
subsequence fixing its incidences and colours and taking limits of
its local data, while retaining the limits on $F$. By
\eqref{budget}, $W$ covers the total limiting $Y$ on the additional
stars outside $F$. If a group $J$ of open edges shares a colour or
an inner endpoint, its outer endpoints are distinct by goodness
or simplicity, respectively. It follows that $W\ge\sum_{e\in J}x_e$.
In particular, all Part I inequalities hold. Its identity~(10)
now has $P=0$, so every term with positive weight vanishes.

\paragraph{Strict inequality for $k\ge3$.}
For heights $x,y,z$ at $v$ put $m_v=\min(xy,xz,yz)$. We claim that
\begin{equation}\label{sample}
 W+\sum_{v\in F}m_v>0 .
\end{equation}
If equality holds, all open edges have height zero since $W=0$,
and every recorded star has at least one edge of height zero
since $m_v=0$. On the fixed finite configuration, independently
sample the colours of the internal edges using the limiting
probabilities $1-u_i(e)$. Keep every other colour fixed.
An edge of height zero has $u_{c_e}(e)=0$ and its other
coordinates are one, so its colour stays fixed with probability one.
In particular, the same sampled assignment applies at both
endpoints of each internal edge, and every open edge retains its
original colour.

For a star with a pure point of colour $k'$ and with distributions
$P,Q$ at the other two points, let $i,j$ be the remaining colours.
Then
\[
 D_v\ge 1-P_iQ_j-P_jQ_i=\Pr(v\text{ is bad}).
\]
Indeed, \eqref{ii-coords} bounds the sum of the two sides from the pure
point, in units of $K$, by $2-P_{k'}-Q_{k'}$. The bound for $i,j$
on the third side is $P_{k'}+Q_{k'}+P_iQ_j+P_jQ_i$.
This is the local inequality used by Grenfell
\cite[Proposition~8]{grenfell}.

Let $N$ count the bad stars after sampling the $m$ internal edges.
By linearity of expectation, $\mathbb E N\le\sum_{v\in F}Y_v/3=2$.
The same assignment can be applied to every graph on the subsequence
because the incidences and boundary colours are fixed. The exterior
stays good, so resistance two gives $N\ge2$ in every outcome.
Each original edge colour maximises its probability, which is at
least $1/3$. By independence the original assignment has probability
at least $3^{-m}$ and gives $N=k$. Hence
\[
  2\ge\mathbb E N\ge2+(k-2)3^{-m}>2 .
\]
This argument samples only a fixed finite set of edges.

\paragraph{Finite verification.}
We give the additional rules implemented in \texttt{rigidity.py}.
An entry $(A,B')$ asserts $A\ge0$ and that $A=0$ implies $B'=0$.
The value $B'=1$ denotes strictness. Start with all linear forms
from Part I. For each vanishing product in its certificate, add
the negative of one factor if the other is strictly positive,
or if the two factors coincide. Likewise add the opposite sign
of each quadratic inequality used in that certificate.
The additional rules are as follows.

\begin{itemize}
\item If an edge of height $x$ has a good endpoint, then $1-x>0$.
At its bad endpoint $Y>1$. At either endpoint $Y=x$ forces
$Y=0$: if $x>0$, the bound $Y\ge2x-xy$ would require $y=1$,
while $Y\ge y>x$. Equality in $Y-2x+y\ge0$ forces $y=0$
for $x<1$, since the left side is at least $(1-x)y$.
For a full group $J$, equality $W=\sum_J x_e$ forces $W=0$
because it forces equality at every outer endpoint.
\item Introduce a variable $xy$ for each pair at a star.
The quantities $xy$, $x(1-y)$, $y(1-x)$, and $(1-x)(1-y)$ are
nonnegative. If $y<1$, equality in $x(1-y)\ge0$ gives $x=0$.
If also $x<1$, the last product is strictly positive.
Include $m_v\le xy$ for each pair and \eqref{sample} for $k\ge3$.
\item The coordinates $p_{ei}=3(1-u_i(e))$ are nonnegative, sum
to three, and have maximum $3-2x_e$ at $i=c_e$. The losses
$z_{ef}=3(1-d_{ef}/K)$ are nonnegative and sum to $Y_v$ at a star.
We have $z_{ef}\ge p_{f,c_e}-2x_e$ because \eqref{ii-coords} with
one index $c_e$ gives $d_{ef}/K\le u_{c_e}(f)+u_{c_e}(e)$.
\end{itemize}

Each row of the new certificate is an integer linear combination
of forms $A$, with positive weights and with all coefficients of
the resulting form zero. Thus every participating form vanishes
and we can append $-B'$ as a new inequality. The final row
forces $1=0$. The script checks all 653 polynomial leaves for
$k=3$, all 663 for $k=4$, and all 88 for $k=2$ with a monochromatic
star. It verifies 1701 identities in total. Only the case stated
in the lemma remains.
\end{proof}

\section{Two disjoint cycles}\label{cycles}
Each colour has an even number of incidences. The $t-2$ good stars
contribute an even number for each colour. At a bad star only the
single colour has odd multiplicity, so it must be the same colour $H$
at both bad stars. The edges of colour $H$ form a perfect matching.
The other edges form disjoint cycles. A cycle with both bad stars would have
even length, since its colour switches at all but two vertices,
and could be recoloured alternately. This would repair both
bad stars. The two bad stars therefore lie on distinct odd cycles.

On each of these cycles let $T$ be the bad star, $U,V$ its cycle
neighbours, and $x,y$ the edges to them. In this section and the
next, $x,y$ name points. We use heights $a=h_x\ge b=h_y$ without
the factor $3/2$. By \eqref{ii-tests},
\[
 D_T\ge f(a,b)=1-a-b+3ab/2,\qquad
 D_U\ge g(a,c)=a(1-3c/4)
\]
where $c$ is the height of the next cycle edge at $U$. We apply
the local estimates of Grenfell \cite[Propositions~4 and~8]{grenfell}
along the cycle.

For a triangle, the next edge joins $U,V$. For $c\le b$ use
$D_U+D_V\ge(a+b)(1-3c/4)$. For $c\ge b$ use
$D_U+D_V\ge g(a,c)+g(c,b)=a+c(1-3(a+b)/4)$. The minimum of the
two bounds occurs at $c=b$. Adding $f$ gives at least
$1+3b(a-b)/4$.

For a longer cycle, let $m$ be the larger height of the next
edges at $U,V$. The other endpoint of the edge attaining $m$
is a fourth star $Z$. Then
\[
 D_U+D_V+D_Z\ge(a+b)(1-3m/4)+m/2.
\]
After adding $f$ and subtracting one we obtain an affine function
of $m$. Its values at $0$ and $2/3$ are $3ab/2$ and
$[(1-3a/2)(1-3b/2)+(3a/2)(3b/2)]/3$, respectively. Both are
nonnegative.

The two sets of stars are disjoint, and \eqref{budget} gives
exactly $\sum D=1$ on each in the limit. The maximum $D$ outside
the two sets tends to zero: if it stayed positive on a
subsequence, we could add a star attaining it to these bounded
sets and contradict \eqref{budget}. For a longer cycle the
affine excess at $m=2/3$ can vanish only at $(a,b)=(2/3,0)$,
which is excluded by Lemma~\ref{strict} at $U$. Hence equality
requires $m=b=0$. For a triangle equality requires $b=c=0$
or $a=b=c>0$. This follows from the slopes of the two bounds in
$c$ and from the excess $3b(a-b)/4$. When $a+b>0$, the first
slope is negative and the second is positive by Lemma~\ref{strict}.

Suppose that $a=b=c>0$ on a triangle. If its point of colour
$H$ at $U$ or $V$ were pure, the local inequality in the
proof of \eqref{sample} would give $D\ge a>g(a,a)$: all entries
of each distribution are at most $1-a$, so
$P_iQ_j+P_jQ_i\le1-a$. At $T$ the two distributions have the
same maximum colour. Each subtracted product is at most
$a(1-a)$, since it uses one entry outside that colour. Thus a
pure point of colour $H$ there would give
$D_T\ge1-2a+2a^2>f(a,a)$. All three edges of colour $H$ have
positive height. By the matching property and simplicity their
outer endpoints are distinct and outside the triangle. Each
has positive $D$ by \eqref{ii-tests}, so each belongs to the second
set of stars. If $b=0$ there, equality gives $D_T=1-a$,
$D_U=a$, and all other $D=0$, so there are at most two such
stars. The other cycle must therefore also be a triangle.
The two triangles and the three matching edges form a triangular
prism component. Colour its matching edges with distinct colours
and each triangle side with the colour of the opposite matching
edge. This repairs both bad stars, a contradiction.

Thus $b=0$ on both cycles. For $a>0$ write $T=(x,y,p)$ and
$U=(x,z,q)$ with colours $I,I,H$ and $I,J,H$, respectively.
The points $y,z$ are pure. In units of $K$, the sides
$xy,xp,yp$ attain their upper bounds $a,1,1$, since these sum
to $3-D_T$. The bound for $yp$ gives $u_I(p)=1$. The bound
for $xp$ with indices $J,H$ is a weighted average of
$u_J(x),u_H(x)$ with weights $u_H(p),u_J(p)$. Since $a>0$,
at most one of those entries of $x$ is one, and that entry
must receive all the weight. The selected minimum colour of $p$
forces $u_H(p)=0$. In order $I,J,H$,
\[
 u(x)=(a,1-a,1),\quad 0<a\le1/2,\quad
 u(p)=(1,1,0).
\]
At $U$, the bound on $xz$ is $1-a$ and the other sides are at
most one. Equality forces all three values. Applying the same
argument to $zq$ and $xq$ gives $u(q)=(1,1,0)$.

\section{The cost of each cycle}
We give the first-order argument of Grenfell \cite[Theorem~9]{grenfell}
on the two disjoint cycles and keep track of the stars used.
We now work with actual distances along the chosen subsequence.
The colours $I,J,H$ also name the corresponding reference points,
and $vw$ denotes $d(v,w)$.

All reference sides are $3/4+O(\rho)$. For sides $b,c$ adjacent
to one reference point and the opposite side $a$, use masses
$(1,1+u,1-u)$, with the sign chosen so that the linear term in the mass
sum is $|u||b-c|$. Taking $|u|=|b-c|/(2a)\le1/2$ by the triangle
inequality gives $(b-c)^2\le4a\rho^2$. The sum of the three sides
is $9/4-\rho^2$. By the construction in Appendix~\ref{coordproof},
a point pure in the limit approaches its reference point: its
coordinate for that colour tends to zero and the factor $L\ell_i$
in the distance bound stays bounded.

For any point $p$ put $c=pH$, $A=pI+pJ$, and $C=IH+JH$.
The masses $(1,1,1,u)$ and $(1,1,1+u,u)$ on $I,J,H,p$ give,
after minimizing over $u>0$,
\begin{equation}\label{four}
 A+c\le3/2+\rho,\qquad A+C+c\le3+2\rho\sqrt{1-c}.
\end{equation}
In the second case the inequality before minimization is
$u(A+C+c-3)\le\rho^2+(1-c)u^2$. The triangle inequality gives
$A+C\ge9/4-\rho^2$, hence $(\sqrt{1-c}+\rho)^2\ge1/4$ and
$c\le M=3/4+\rho-\rho^2$.

For a point $v$ approaching $I$, write $l=vI$,
$\alpha_J=vJ-IJ$, and $\alpha_H=vH-IH$. Splitting unit mass at $I$
into $1-u$ at $I$ and $u$ at $v$ gives
\[
 \alpha_J+\alpha_H\le-l+ul+\rho^2/u=-l+o(\rho).
\]
For $l>0$ choose $u=\min(1,\rho/\sqrt l)$, and for $l=0$ choose
$u=1$. The error $ul+\rho^2/u$ is at most
$2\rho\sqrt l+2\rho^2=o(\rho)$. Ptolemy's inequality gives
$IH\,\alpha_J-IJ\,\alpha_H\le l\,JH$. Consequently
\[
 (IH+IJ)\alpha_J\le l(JH-IJ)+o(\rho)=o(\rho),
\]
and the same upper bound holds for $(IH+IJ)\alpha_H$.
For $w$ approaching $J$, set $k=wJ$. Ptolemy gives
$IJ\,vw\le vJ\,wI+lk$. Since $|\alpha_J|\le l$ and
$|wI-IJ|\le k$ by the triangle inequality, expansion yields
\[
 vw\le IJ+\alpha_J+(wI-IJ)+O(lk).
\]
For a star approaching three different reference points with
displacements $l_1,l_2,l_3$, sum these estimates and use the split
mass bound at each point to obtain
\begin{equation}\label{move}
 \dd\ge\sum_i l_i-O\Big(\sum_{i<j}l_i l_j\Big)-o(\rho).
\end{equation}
Each product is bounded by the maximum displacement times either
factor. We can absorb all the products into an $o(1)$ multiple of
$l_2+l_3$, giving $\dd\ge l_1-o(\rho)$. We can also absorb them
into an $o(1)$ multiple of $l_1+l_2+l_3$, giving
$\dd\ge(1-o(1))(l_1+l_2)-o(\rho)$.
To track the errors on both cycles, let $\eta$ be the largest
displacement among the finitely many points used below that approach
their reference points. Then $\eta\to0$. Each split-mass error is at
most $2\rho(\sqrt\eta+\rho)$, and $l|JH-IJ|=O(\rho\eta)$.
Thus the additive errors just obtained sum to $o(\rho)$.
The product terms are absorbed as above, without assuming
$\eta=O(\rho)$.

For $v$ approaching $H$ and arbitrary $p$, add the Ptolemy bounds
using $HI$ and $HJ$. The split mass bound at $H$ and the first
inequality of \eqref{four} give
\begin{equation}\label{last}
 C(pv-c)\le vH\, A+c(vI+vJ-C)
 \le vH(3/2+\rho-2c)+o(\rho).
\end{equation}
The error is uniform over $p$ since $c\le1$ and the split mass
bound depends only on $v$. The upper bound for $pv$ is increasing
in $c$ for small $\rho$, as $vH=o(1)$ and $C\to3/2$.
Substituting $c=M$ gives $pv\le M+o(\rho)$ because
$3/2+\rho-2M\le0$ for small $\rho$.

\paragraph{Case $a=0$.}
Both repeated points $x,y$ at $T$ approach $I$. Their distance
is at most $xI+yI$, and each other side at $T$ is at most
$M+o(\rho)$ by \eqref{last} with the reference labels permuted.
The two distinct cycle neighbours have limiting $D=0$, so their
points have height zero by \eqref{ii-tests} and their colours are
distinct. Thus their deficits cover $xI$ and $yI$ by \eqref{move},
up to $o(\rho)$. The total deficit on these three stars is at
least $9/4-2M-o(\rho)\ge3/4-2\rho-o(\rho)$.

\paragraph{Case $a>0$.}
The limiting lengths of $xy,xz$ and the convergence of $y,z$
to $I,J$ imply $xI/K\to a$ and $xJ/K\to1-a$. For $l=yI$ and
$k=zJ$, Ptolemy's inequality gives
\[
 xy\le xI+(1-a+o(1))l+o(\rho),\qquad
 xz\le xJ+(a+o(1))k+o(\rho).
\]
For example, $IJ\,xy\le xI\,yJ+xJ\,l$, where
$yJ-IJ\le o(\rho)$ and $xJ/IJ=1-a+o(1)$.
Also, $yp+zq\le C+o(1)(l+k)+o(\rho)$ by the estimate for
points approaching different reference points. Here the products
$l\,pH$ and $k\,qH$ give the terms $o(1)(l+k)$.
The outer endpoint of $y$ is $V$. The outer endpoint of $z$ is
also $V$ on a triangle. On a longer cycle it is either the fourth
star $Z$ or outside both selected sets. In the last case the maximum
outside the sets tends to zero by Section~\ref{cycles}. In every case
these outer stars have limiting $D=0$, so they approach three
different reference points. By \eqref{move}
these stars cover the displacement terms above, up to $o(\rho)$,
whether the endpoints coincide or are distinct. Indeed, the
two coefficients tend to $1-a$ and $a$, both less than one,
while \eqref{move} gives a coefficient $1-o(1)$ for either
one displacement or their sum.

Now use \eqref{four} with $c=xH$ and $A=xI+xJ$. Set
$\lambda=(pH+qH)/C=o(1)$. By \eqref{last} for $xp,xq$, the
sum of the perimeters at $T,U$ minus the deficits of the
outer stars just used is at most
\begin{align*}
 A+C+2c+\lambda(3/2+\rho-2c)+o(\rho)
 &\le 3+c+2\rho\sqrt{1-c}+\lambda(3/2+\rho-2c)+o(\rho)\\
 &\le 15/4+2\rho-3\rho^2+o(\rho).
\end{align*}
The derivative $1-\rho/\sqrt{1-c}-2\lambda$ is positive on
$[0,M]$ for small $\rho$. Substitute $M$ and drop the
nonpositive term with $\lambda$. Subtracting this bound from
$9/2$ again gives a deficit of at least $3/4-2\rho-o(\rho)$.

\paragraph{Proof of Theorem~\ref{main}.}
Each cycle uses at most four stars, all on that cycle. Thus
there is no overlap between the stars charged to the two cycles.
The remaining deficits include at least $t-8$ terms. Their
sum is at least the sum of the $t-8$ smallest deficits.
Set $E=\sum_{j=9}^t(\dd_{(j)}-\rho^2)\ge0$. Since $\rho=O(1/t)$,
completing the square gives
\[
 B\ge\frac32-\frac4{t-8}+(t-8)\left(\rho-\frac2{t-8}\right)^2
 +E-o(1/t).
\]
For minimisers, Part I gives $B\le3/2-4/(t+2)$. The same
$B\le3/2-4/t+o(1/t)$ holds for the near-minimisers in the theorem.
Since $4/(t-8)-4/t=O(t^{-2})$, multiplying the last display by $t$
and comparing gives
\[
 t(t-8)\left(\rho-\frac2{t-8}\right)^2+tE=o(1).
\]
Thus $t\rho\to2$ and $tE\to0$, and the two bounds give
$t(B-3/2)+4\to0$. Also
\[
 t\sum_{j=9}^t|\dd_{(j)}-4/t^2|
 \le tE+(1-8/t)|(t\rho)^2-4|\to0 .
\]
These conclusions hold on a further subsequence of every initial
subsequence. If uniformity failed, we could choose one graph and
metric at each of a sequence of increasing orders with a fixed
positive lower bound on one absolute rescaled error. The further
subsequence just constructed rules this out.
\hfill$\square$

\section{Resistance growing with graph order}
\begin{thm}\label{ii-res}
Let $a=5r/12$. If an admissible pseudometric has a triple of
perimeter $9/4$, then $B\ge a$. In general, for $r>0$ and $t>3r$,
\[
 \gap(\LX)\ge a-\frac{(76r/9)^2}{(t-3r)(1-2\sqrt{a/t})^2}.
\]
In particular, $\gap(\LX)\ge5r/12-O(r^2/t)$ when $r=o(t)$.
\end{thm}
\begin{proof}
Use exact coordinate minima as colours. The local tests in
\eqref{ii-tests} then hold before taking limits, by Part I
(Lemma~\ref{tests}). In particular, $Y\ge x$ and $Y\ge1$ at a
bad star. If two points of a star have the same colour and
heights $x,y$, we also have
\begin{equation}\label{pair}
 3Y+x+y\ge5.
\end{equation}
The verification has 12 rows. Put the coordinates of the first
point in increasing order $012$, with the chosen colour first.
The second point has order $012$ or $021$, and the third has
any of the six orders. For each pair, bound $d/K$ by a weighted
average of the three bounds in \eqref{ii-coords}. The resulting
difference of the two sides is affine in each vector separately.
For a fixed ordering it suffices to check the three corners
$(0,1,1)$, $(1/2,1/2,1)$, and $(2/3,2/3,2/3)$ in that order,
as in Part I (Lemma~\ref{tests}). The function
\texttt{pair\_bound} in \texttt{rigidity.py} contains the integer
weights and all $12\cdot27$ checks.

Let $S$ consist of the $k$ bad stars. Fix the colours of all
edges from $S$ to good stars. At $b$ stars in $S$ at least
two of these fixed edges share a colour. Let $F$ consist of
the remaining $k-b$ stars.

We can repair at least half the stars in $F$ while preserving
every good star. Take the larger side of a maximum cut of the
subgraph induced by $F$. Each vertex has at most one neighbour
on its own side, since moving the vertex cannot increase the
cut and its degree is at most three. The edges internal to
that side thus form a matching. Each endpoint of such an edge
has at least two neighbours in $F$, so it has at most one
fixed colour. Assign each matching edge a colour that avoids
the fixed colours of both endpoints. At each vertex on the
chosen side the colours assigned so far are distinct. Fill
its remaining positions independently, since any remaining
unfixed edge reaches a vertex outside that side. The resulting
number of bad stars is at most $k-(k-b)/2$, hence $2r\le k+b$.

If $k\ge5r/3$, take $\lceil5r/3\rceil$ bad stars and use $Y\ge1$.
Otherwise, take all bad stars and select $2r-k$ of the $b$
stars with a repeated boundary pair. Include the good endpoints
of both edges of each selected pair. Charge $x/3$ at the good
endpoint of an edge of height $x$. Each good endpoint can
cover up to three such charges by $Y\ge x$. By \eqref{pair}
each selected bad star and its two charges give at least
$5/3$. The other bad stars contribute at least one each. In
total, on at most $k+2(2r-k)\le3r$ stars, we have
\[
 \sum Y\ge k+\tfrac23(2r-k)\ge5r/3.
\]
If $K=3/4$ from a triple of perimeter $9/4$, this gives $B\ge a$.
Otherwise we may assume $B<a$. Take a minimum-deficit star
for the reference triple and use $\rho^2\le B/t<a/t<1/4$.
Converting the bound from $Y$ to $\dd$ on the selected stars
and using $\dd\ge\rho^2$ on the remaining stars gives
\[
 B\ge a-(76r/9)(K-3/4)+(t-3r)\rho^2 .
\]
Apply \eqref{ii-coords}, bound $1-2\rho\ge1-2\sqrt{a/t}$, and
minimize the resulting quadratic in $\rho$.
\end{proof}

\appendix
\section{Construction of the coordinates}\label{coordproof}
We give the coordinate construction from Grenfell
\cite[Lemma~2]{grenfell} and derive the extremal bound without
differentiating the product of the sides. Let $a,b,c$ be the
reference sides opposite $r_1,r_2,r_3$, respectively, with
$S=a+b+c=9/4-\rho^2>2$ and $P=ab+bc+ca$. Each side belongs to
$(0,1]$ since a zero side would leave $S\le2$. The masses
$a(S-2a),b(S-2b),c(S-2c)$ are positive and sum to $4P-S^2$.
The sum of weighted distances from each of the three points is
$2abc$. The mass inequality gives
\begin{equation}\label{prod}
 4P-S^2\ge4abc.
\end{equation}

Write $\ell_1=\sqrt{bc/a}$ and define $\ell_2,\ell_3$ cyclically,
so that $d(r_i,r_j)=\ell_i\ell_j$ for $i\ne j$. Put
$A=\sum_i1/\ell_i=S/\sqrt{abc}$ and $z_i(v)=d(v,r_i)/\ell_i$.
The masses $1/\ell_i$ at the reference points and an additional
mass $w$ at $v$ give $12+4w\sum_i z_i(v)\le(A+w)^2$.
Thus $A^2\ge12$ and minimizing over $w>0$ gives
$\sum_i z_i(v)\le2L$, where $L=(A+\sqrt{A^2-12})/4$.
Ptolemy gives $z_i\le z_j+z_k$, so each $z_i\le L$.
Increase the coordinates $z_i/L$ within the unit cube to
obtain a vector $u(v)$ with sum two. Then
$d(v,r_i)\le L\ell_i u_i(v)$. Applying Ptolemy to $e,f,r_i,r_j$
gives the distance bounds of \eqref{ii-coords} with $K=L^2$.
Since $A\ge\sqrt{12}$, we have $K\ge3/4$.

For fixed $S$, the largest $A$ corresponds to the smallest $abc$
in the compact region defined by \eqref{prod}, the sum condition,
and the unit cube. If $a=0$, then \eqref{prod} gives
$-(b-c)^2\ge0$, so $b=c=S/2>1$, outside the cube.
If $a=1$, the difference between the two sides of \eqref{prod}
is $-(b+c-1)^2<0$. These arguments apply to each side, so a
minimizer lies in the interior of the cube. If all sides are
distinct, then $z^3-Sz^2+Pz-abc$ has three simple roots in
$(0,1)$. Increase the constant term slightly. The polynomial
still changes sign across the ends of three disjoint small
intervals about the roots, so it has one root in each interval.
The new sides have the same sum and the same $P$ but a smaller
product, and they still satisfy \eqref{prod}. If \eqref{prod}
were strict at a minimizer, separating two equal sides slightly
while keeping their sum fixed would lower the product and
preserve feasibility by continuity. Hence at a minimizer
$b=c$ after permutation, and equality holds in \eqref{prod}.

It follows that $a=4b(1-b)$. Writing $b=(1+v)/2$ gives
$v=1/2\pm\rho$, $a=1-v^2$, and
\[
 K=\frac{(2-v+|1-2v|)^2}{4(1-v^2)}.
\]
The two increments above $3/4$ are $2\rho/(1-2\rho)$ and
$2\rho/(1-2\rho/3)$. Since $K$ increases with $A$, this proves
the upper bound of \eqref{ii-coords} for every reference triple.

\section{Scope of verification}
In the review package, \texttt{python -B rigidity.py} also runs
the Part I verifier. Verification requires Python 3.10 or later
with assertions enabled. The file \texttt{rigidity.json.gz}
stores the proofs in the order of the depth-first tree traversal.
A row is a list of pairs giving a zero-based form index and a
positive weight. After checking an identity the script appends
the forms implied by equality in row order, once per distinct
index in that row. Verification uses integer arithmetic.
Linear programming served only to find the weights.

The proof uses the Part I nine-star results and certificates
and its upper-bound construction. The matching bounds of
Grenfell \cite[Section~6]{grenfell} have separate certificates in the
review package, generated without using Grenfell's certificate files.
This proof uses neither matching bound.
The limiting arguments, combinatorial reductions, and coordinate
construction are written proofs. The argument and code were
prepared by an OpenAI model. The paper awaits review.

\begingroup\small\raggedright

\endgroup
\end{document}